\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{booktabs,array}
\usepackage{needspace}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two-point concentration for edgeless vertex-minors of random graphs},pdfauthor={John Tripodo},pdfsubject={Edgeless vertex-minors and principal coranks of random graphs}}
\newcommand{\companion}{\href{https://github.com/jjtripodo-lgtm/vertex-minor-threshold/tree/b64a82642831a79556d9333f264b59d5abd07684}{\texttt{vertex-minor-threshold} (commit \texttt{b64a8264})}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\DeclareMathOperator{\corank}{corank}
\DeclareMathOperator{\Var}{Var}

\title{Two-point concentration for edgeless vertex-minors of random graphs}
\author{John Tripodo}
\thanks{ORCID: \href{https://orcid.org/0009-0006-9180-4953}{0009-0006-9180-4953}.}
\date{30 November 2026}

\begin{document}

\begin{abstract}
A vertex-minor of a graph is what remains after repeatedly replacing the neighborhood of
some vertex by its complement and deleting vertices. We ask how large an edgeless
vertex-minor a uniformly random graph $G(n,1/2)$ has. Ascoli, Frederickson, Frederickson,
McFarland and Post showed that with high probability it has at most
$(1+o(1))\sqrt{2\log_2 3}\,\sqrt n\approx1.78\sqrt n$ vertices and, by their universality
theorem, at least about $0.91\sqrt n$. We show
that the upper bound is sharp in a strong sense:
if $r$ solves $r(r+1)/2=n\log_2 3$ and $j$ is an integer nearest to $r$, then the largest
edgeless vertex-minor has size $j-1$ or $j$ with probability $1-2^{-\Omega(\sqrt n)}$, and for almost every $n$ its
size is exactly $\lfloor r\rfloor$ with probability $1-O(1/n)$. The same holds for a
uniformly random pure stabilizer state, where the quantity is the largest number of
independent stabilizers whose values a single product Pauli measurement determines. A second
theorem gives the same two-point behavior for the largest corank of a principal submatrix
of the adjacency matrix of $G(n,1/2)$, and of a uniformly random symmetric binary matrix.
The main tool is a second-moment estimate based on a stratified form of classical
polar-space intersection counts. As consequences we determine
the best single-shot outcome probability of a product Pauli measurement on a random graph or
stabilizer state to within a factor of two, and give the upper bound
$E_g\le n-\sqrt{2\log_2 3}\,\sqrt n+O(1)$ for its geometric entanglement with high probability.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Vertex-minors}
Let $G$ be a graph and $v$ a vertex. \emph{Local complementation} at $v$ replaces the
subgraph induced on the neighborhood of $v$ by its complement and leaves all other
adjacencies unchanged. Two graphs are \emph{locally equivalent} if one can be turned into the
other by a sequence of local complementations, and a \emph{vertex-minor} of $G$ is an induced
subgraph of a graph locally equivalent to $G$. Vertex-minors play the role for rank-width
that minors play for tree-width~\cite{Oum}, and they go back to Bouchet's isotropic
systems~\cite{Bou87,Bou88}; see~\cite{Goo} for a recent account of local complementation in
these terms. In quantum information, local complementation describes exactly
how a graph state changes under local Clifford operations~\cite{VDD}, and deleting a vertex
corresponds to a single-qubit Pauli measurement~\cite{HEB}; so vertex-minors describe which graph states can be reached
from a given one by local Clifford operations, local Pauli measurements and classical
communication.

We study
\[
  a(G)=\max\{\alpha(H): H\text{ is locally equivalent to }G\},
\]
the largest independence number over the local equivalence class of $G$; equivalently,
$a(G)$ is the number of vertices of the largest edgeless vertex-minor of $G$. For example, for $n\ge2$,
$\alpha(K_n)=1$, but local complementation at one vertex turns $K_n$ into a star, so
$a(K_n)=n-1$ (local complementation preserves connectivity, so $a(K_n)<n$).

Ascoli, Frederickson, Frederickson, McFarland and Post~\cite{AFFMP} introduced the
vertex-minor Ramsey function and showed~\cite[discussion after Thm.~8, and its proof]{AFFMP}
that for $G\sim G(n,1/2)$ and every $\varepsilon>0$, with high probability
$a(G)<(1+\varepsilon)c\sqrt n$, where
\[
  c=\sqrt{2\log_2 3}\approx1.7804.
\]
Their argument is a union bound over the at most $3^n$ graphs locally equivalent to a given
graph, a count due to Bahramgiri and Beigi~\cite{BB}. They also proved
that $G(n,1/2)$ is with high probability $k$-vertex-minor universal for
$n\ge(1+\varepsilon)k^2/(2\log_2(4/3))$~\cite[Thm.~3]{AFFMP}; since universality includes the
edgeless target, $a(G)\ge(1-\varepsilon)\alpha\sqrt n$ with high probability, where
$\alpha=\sqrt{2\log_2(4/3)}\approx0.911$. So the order $\sqrt n$ was known, and the question was
the constant. Our main result is that the union bound is sharp, down to two consecutive
integers. (Theorem and conjecture numbers for~\cite{AFFMP} refer to its LIPIcs version.)

\subsection{Main results}
Throughout, $G_n\sim G(n,1/2)$. For $q\ge2$ let $r_q(n)$ be the positive root of
\[
  \frac{r(r+1)}{2}=n\log_2 q,\qquad\text{i.e. } r_q(n)=\tfrac12\bigl(\sqrt{1+8n\log_2q}-1\bigr),
\]
and write $r=r_3(n)=c\sqrt n-\tfrac12+o(1)$.

\begin{theorem}\label{thm:two}
Let $j$ be an integer nearest to $r=r_3(n)$ (either one at a tie). There is an absolute
constant $\eta>0$ (the proof gives any $\eta<c/4$) such that
\[
  \Prob\bigl(a(G_n)\in\{j-1,j\}\bigr)\ge1-O(2^{-\eta\sqrt n})
  \qquad\text{and}\qquad \Var a(G_n)\le\tfrac14+o(1).
\]
Moreover, for all but $O(\sqrt N\log N)$ integers $n\le N$,
$\Prob\bigl(a(G_n)=\lfloor r\rfloor\bigr)=1-O(1/n)$.
\end{theorem}

The natural home of Theorem~\ref{thm:two} is linear algebra over $\F$. A graph $G$ with
adjacency matrix $A$ corresponds to the subspace $L_A=\{(x,Ax):x\in\F^n\}$ of $\F^{2n}$, which
is Lagrangian for the standard symplectic form, and $a(G)$ is the largest dimension of the
intersection of $L_A$ with one of $3^n$ fixed ``product'' Lagrangians (Section~\ref{sec:setup}).
A uniformly random Lagrangian is the unsigned stabilizer group of a uniformly random pure
$n$-qubit stabilizer state.

\begin{theorem}\label{thm:lagr}
Let $L$ be uniform among Lagrangian subspaces of $\F^{2n}$ and $F(L)=\max_P\dim(L\cap P)$, the
maximum over the $3^n$ product Lagrangians. Then $F(L)$ satisfies all conclusions of
Theorem~\ref{thm:two}. In addition, for every $n\ge1$,
\[
  \Var F(L)\le\frac{2^n-1}{2^n+1}<1 .
\]
\end{theorem}
For graphs the same argument gives $\Var a(G_n)<3$ for every $n$ (Section~\ref{sec:conc}).

The same method gives the corresponding statement for principal submatrices. Write
$A[S]$ for the principal submatrix on rows and columns $S$.

\begin{theorem}\label{thm:corank}
\textup{(a)} Let $A$ be a uniformly random symmetric $n\times n$ binary matrix (diagonal
included) and $j_2$ an integer nearest to $r_2(n)$, the root of $r(r+1)/2=n$. Then
$\max_{S\subseteq[n]}\corank A[S]\in\{j_2-1,j_2\}$ with probability $1-O(2^{-\eta\sqrt n})$.

\textup{(b)} Let $B$ be the adjacency matrix of $G_n$, let $r'$ be the positive root of
$r'(r'-1)/2=n-1$, and $j'$ an integer nearest to $r'$. Then
$\max_{S\subseteq[n]}\corank B[S]\in\{j'-1,j'\}$ with probability $1-O(2^{-\eta\sqrt n})$.

In both cases the variance is at most $\tfrac14+o(1)$, and outside a set of sizes $n$ of
density zero the maximum equals $\lfloor r_2\rfloor$, respectively $\lfloor r'\rfloor$, with
probability $1-O(1/n)$.
\end{theorem}

Since $r'-r_2\to1$, the adjacency matrix of a random graph typically has largest principal
corank one more than a uniformly random symmetric matrix of the same size. The two statistics
always differ by at most one under a natural coupling (Remark~\ref{rem:coupling}), so part (b)
is not a consequence of part (a).

\subsection{The idea}
Let $Y_k$ be the number of product Lagrangians $P$ with $\dim(L\cap P)=k$. The first-moment bound below has the same threshold exponent as the
union bound of~\cite{AFFMP}; it counts frame intersections rather than locally equivalent graphs. For the lower bound one would like a second
moment argument, but the naive one fails badly at the sharp constant: the expected number of
pairs of $k$-dimensional subspaces of $L\cap P$ is dominated by frames $P$ with $\dim(L\cap P)$
much larger than $k$ (Remark~\ref{rem:naive}). We avoid this by counting \emph{exact}
intersections, and for that we compute exactly the joint law of $\dim(L\cap P)$,
$\dim(L\cap Q)$ and $\dim(L\cap P\cap Q)$ for any two Lagrangians $P,Q$
(Lemma~\ref{lem:exactpair}). The formula has a structural constraint, $\dim(P\cap Q)$ cannot be
too large compared to the two intersections, which removes the problematic close pairs. With it
we bound the normalized second factorial moment of $Y_k$ above by
$1+O(2^{-k/4}(1+\lambda_k^{-1}))$ for $k=r+O(1)$, where $\lambda_k=\E Y_k$
(Proposition~\ref{prop:fm}). At the lower edge of the two-point window this upper bound is
$1+o(1)$, and Chebyshev's inequality gives the required lower tail.

\subsection{Quantum consequences}
For a stabilizer state, $2^{-n+F(L)}$ is the largest probability of a complete outcome of a
measurement in a product of single-qubit Pauli bases (Section~\ref{sec:quantum}). Hence for a
random graph state or stabilizer state the best such probability is $2^{-n+j-1}$ or
$2^{-n+j}$ with probability $1-2^{-\Omega(\sqrt n)}$. Since these outcome states are product
states, the geometric entanglement $E_g$ is at most $n-j+1=n-c\sqrt n+O(1)$ with the same
probability. The deterministic graph-state inequality follows also from the spectral
identities of~\cite{DP05,RP05}. Ghosh, Hangleiter and Helsen obtained a graph-state
geometric-entanglement deficit bound at scale $n^{1/4}/\log n$
~\cite[Thms.~3 and 9]{GHH}, and proved
$\Prob[E_g\le n-\kappa_2\sqrt n\log n]\le O(2^{-\sqrt n})$ for some constant $\kappa_2$
for random stabilizer and graph states~\cite[Thm.~4, Cor.~3]{GHH}.
Our high-probability upper bound has deficit $c\sqrt n-O(1)$; combined with their lower bound,
it gives $E_g=n-\tilde\Theta(\sqrt n)$ with high probability.

\subsection{What is new}
The upper bound $\Prob(F\ge k)\le4\cdot2^{\Delta_k}$ below has the same threshold
exponent as the orbit union bound of~\cite{AFFMP}, but counts frame intersections.
A lower bound of the same order,
$(\alpha-o(1))\sqrt n$, follows from their universality theorem. Our contribution for $a(G)$ is
the sharp constant: a lower bound matching the union bound, the two-point window, and the
density-one statement. We also establish the uniform-stabilizer version, the high-probability
upper bound on $E_g$, Theorem~\ref{thm:corank} and the prime-field extension
(Theorem~\ref{thm:qudit}). The exact pair laws (Lemmas~\ref{lem:exactpair} and~\ref{lem:orthpair})
are stratified versions of classical polar-space intersection counts. In the
symplectic dual polar graph, summing the joint law over the triple-intersection
dimension gives $p^{h}_{n-k,n-l}/T_n$, in the usual intersection-number notation;
see Ma, Guo, Li and Wang~\cite{MGLW}, who trace these counts to Wan et al.\
Our use of the stratified formula is to obtain the uniform factorial-moment estimate,
not to claim priority for the underlying counts. The Pauli and local-complementation
identities are classical~\cite{DP05,RP05,GS}; the contribution is their random-instance
concentration.

Three questions should be kept apart. Here the edgeless vertex-minor may sit on \emph{any}
vertex set. Vertex-minor \emph{universality}~\cite{AFFMP,CX} asks for every target graph on a
\emph{prescribed} vertex set. Ascoli et al.\ conjecture a sharp threshold there: some
$C\in[0.911,1.78]$ such that $G(n,1/2)$ is with high probability $(C-\varepsilon)\sqrt n$-universal
but not $(C+\varepsilon)\sqrt n$-universal~\cite[Conj.~31]{AFFMP}. Our theorem is the analogous
sharp threshold for the single edgeless target on a free vertex set; it does not resolve
Conjecture~31, but shows that the union-bound value $c\approx1.78$ is attained for this target.
For the $p$-dependent universality conjecture~\cite[Conj.~32]{AFFMP}, Chao and Xu~\cite{CX}
prove it, up to a logarithmic factor, for $\Omega(\log n/\sqrt n)\le p\le1/2$. The vertex-minor \emph{Ramsey function}~\cite{AFFMP,Bae} is a worst case
over all graphs. We address neither of the last two, our proof gives no efficient algorithm,
and we do not determine the limiting distribution at the sizes $n$ where $\Delta_j$ stays
bounded (Section~\ref{sec:open}).

\needspace{12\baselineskip}
\subsection{Notation}
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.6\textwidth}@{}}
\toprule
$\gb mj$ & Gaussian binomial coefficient over $\F$ (number of $j$-subspaces of $\F^m$); $0$ outside $0\le j\le m$\\
$T_m=\prod_{i=1}^m(2^i+1)$ & number of Lagrangians in $\F^{2m}$\\
$p_w=T_{n-w}/T_n$ & probability that a fixed isotropic $w$-space lies in a uniform Lagrangian\\
$c_m=\prod_{i=1}^m(1+2^{-i})^{-1}$ & probability that a uniform Lagrangian of $\F^{2m}$ meets a fixed one trivially\\
$b_d$ & probability that a uniform symmetric $d\times d$ binary matrix is nonsingular ($b_0=1$)\\
$\mu=\mu_k=\gb nk p_k$ & expected number of $k$-subspaces of $L\cap P$\\
$Y_k$, $\lambda_k=\E Y_k$ & number of frames $P$ with $\dim(L\cap P)=k$, and its mean\\
$\Delta_k=n\log_2q-k(k+1)/2$ & exponent of the first moment for a menu of $q^n$ frames; $\Delta_k=(r_q-k)(r_q+k+1)/2$\\
$A_\infty=\prod_{i\ge1}(1-2^{-i})$, $c_\infty=\lim c_m$ & $D=\prod_{i\ge1}(1-2^{-2i})^{-1}=c_\infty/A_\infty\approx1.4524$\\
$\mathbf Z$, $\mathcal E=\{L\cap\mathbf Z=0\}$ & the vertical frame, and the event that $L$ is a graph\\
\bottomrule
\end{tabular}
\end{center}

\section{Setup}\label{sec:setup}

\subsection{Lagrangians and product frames}
Let $V=(\F^2)^n$, with the symplectic form
\[\omega((x,z),(x',z'))=x\cdot z'+z\cdot x'.\]
A
\emph{Lagrangian} is an $n$-dimensional subspace $L$ with $\omega(L,L)=0$. The three
lines of $\F^2$ are $X=\langle(1,0)\rangle$, $Z=\langle(0,1)\rangle$ and $Y=\langle(1,1)\rangle$. A \emph{product Lagrangian}, or \emph{frame}, is $P=\bigoplus_i\ell_i$ with
$\ell_i\in\{X,Y,Z\}$; two frames are at \emph{distance} $h$ if they differ in $h$ coordinates,
so $\dim(P\cap Q)=n-h$. The vertical frame is $\mathbf Z=Z^{\oplus n}$.

For a symmetric $A\in\F^{n\times n}$ the subspace $L_A=\{(x,Ax)\}$ is Lagrangian, and every
Lagrangian transverse to $\mathbf Z$ has this form. If $P$ has $X$ on $S_X$, $Y$ on $S_Y$ and $Z$
elsewhere, with $S=S_X\cup S_Y$ and $d=\mathbf 1_{S_Y}$, then
\begin{equation}\label{eq:nullity}
  L_A\cap P\cong\ker\bigl(A[S]+\operatorname{diag}(d)\bigr).
\end{equation}
So the diagonal of $A$ does not affect $F(L_A)$, and for the $2^n$ frames using only $X$ and $Z$
one gets the coranks of the principal submatrices of $A$.

\begin{proposition}[{Bouchet~\cite{Bou87,Bou88}; in this form~\cite[Props.~II.2 and C.4]{GS}}]\label{prop:identity}
For every graph $G$ with adjacency matrix $A$, $a(G)=F(L_A)$.
\end{proposition}
Goodenough and Sales state this as: the largest independence number over the local
equivalence class equals the largest nullity
$\nu(P)=\dim(S\cap\langle C_P,i\rangle)$ of a complete Pauli string $P$, where $S$ is the stabilizer group. Modulo phases, $S$ is $L_A$ and
$\langle C_P,i\rangle$ is the frame spanned by the single-qubit Paulis of $P$, so
$\nu(P)=\dim(L_A\cap P)$. We include a sketch for orientation.
\begin{proof}[Sketch]
Local complementation at $v$, and changing $A_{vv}$, are induced by local symplectic maps, which
permute frames; conversely, every local symplectic map taking one graph Lagrangian to another is
a composition of local complementations~\cite{VDD}. An independent set $I$ gives $\dim(L_A\cap P)\ge|I|$ for the frame with $X$ on
$I$ and $Z$ elsewhere. Conversely, by~\eqref{eq:nullity} a frame gives a principal submatrix
with modified diagonal of nullity $m$, and symmetric Gaussian elimination by pivots on loops and
on edges (which are local complementations) turns it into a zero block on $m$ vertices, an
edgeless vertex-minor. A complete proof is~\cite[Props.~II.2 and C.4]{GS}.
\end{proof}

\subsection{Counting}
We use the standard facts
\begin{align}
  &2^{j(m-j)}\le\gb mj\le4\cdot2^{j(m-j)}\quad(0\le j\le m), \label{eq:gauss}\\
  &c_m\ge\tfrac13, \label{eq:patch}\\
  &b_{2t}=b_{2t-1}=\textstyle\prod_{i=1}^t(1-2^{1-2i})\ge\tfrac5{12}, \label{eq:bh}
\end{align}
the last from the recurrence $b_d=\frac12b_{d-1}+\frac12(1-2^{1-d})b_{d-2}$ of MacWilliams~\cite{MW}. Since
$p_k\le2^{-(kn-k(k-1)/2)}$, \eqref{eq:gauss} gives
$2^{-k(k+1)/2}/3\le\mu_k\le4\cdot2^{-k(k+1)/2}$. Conditional on $\mathcal E$, the Lagrangian
is $L_A$ with $A$ uniform symmetric; deleting the diagonal gives exactly $G(n,1/2)$ and does
not change $F$. Hence
\begin{equation}\label{eq:graphpatch}
  a(G_n)\ \overset{d}{=}\ \bigl(F(L)\mid\mathcal E\bigr),\qquad
  \Prob(\mathcal A\mid\mathcal E)\le3\,\Prob(\mathcal A)\ \text{ for every event }\mathcal A.
\end{equation}

\section{The exact pair law}\label{sec:exact}

\begin{lemma}[Exact pair law]\label{lem:exactpair}
Let $P,Q$ be Lagrangians of $\F^{2n}$ with $\dim(P\cap Q)=r_0=n-h$, and $L$ uniform. For
$k,l,s\ge0$ the probability that $\dim(L\cap P)=k$, $\dim(L\cap Q)=l$ and
$\dim(L\cap P\cap Q)=s$ equals
\begin{equation}\label{eq:exactpair}
  \gb{r_0}{s}\gb{h}{k-s}\gb{h-k+s}{l-s}\,2^{(r_0-s)(k+l-2s)}\,p_{k+l-s}\,
  c_{n-k-l+s}\,b_{h-k-l+2s},
\end{equation}
interpreted as zero unless $0\le s\le\min(k,l,r_0)$, $k+l-2s\le h$ and $k+l-s\le n$
(and with Gaussian coefficients outside their range read as zero). In particular this event forces
$h\ge k+l-2s$. For one Lagrangian, $\Prob(\dim(L\cap P)=k)=\mu_k\,c_{n-k}$.
\end{lemma}

\begin{proof}
Let $R=P\cap Q$. On the event, put $C=L\cap P$ and $D=L\cap Q$. Then
$C\cap Q=D\cap P=C\cap D=L\cap R=:S$ has dimension $s$, and $C\perp D$ since both lie in $L$.
The form $\omega$ pairs $P/R$ and $Q/R$ perfectly (as $P^\perp=P$ and $Q^\perp=Q$, the
radical of $\omega$ on $P+Q$ is $(P+Q)^\perp=R$), and the images of $C/S$ and $D/S$ there have
dimensions $k-s$ and $l-s$ and annihilate each other, so $(k-s)+(l-s)\le h$.

\emph{Counting $C$.} Choose $S\le R$, then the image of $C$ in $P/R$ (a $(k-s)$-space), then a
linear map from that image to $R/S$; this gives $\gb{r_0}s\gb h{k-s}2^{(r_0-s)(k-s)}$ subspaces
$C\le P$ with $C\cap Q=S$.

\emph{Counting $D$.} Given $C$, the space $Q\cap C^\perp$ has dimension $n-k+s$ and contains $R$.
A valid $D/S$ meets $R/S$ trivially, so it is the graph of a linear map to $R/S$ from its image
in the $(h-k+s)$-dimensional space $(Q\cap C^\perp)/R$; this gives
$\gb{h-k+s}{l-s}2^{(r_0-s)(l-s)}$ choices.

\emph{Completing $L$.} $W=C+D$ is isotropic of dimension $w=k+l-s$, and $W\le L$ with
probability $p_w$. Given this, the image $L'$ of $L$ in $W^\perp/W$ (a symplectic space of rank
$m=n-w$) is a uniform Lagrangian. The images $P'=((P\cap W^\perp)+W)/W$ and $Q'$ are Lagrangian,
and $P'\cap Q'$ is the image of $R$, of dimension $r_0-s$: if $x\in P\cap W^\perp$ and
$y\in Q\cap W^\perp$ differ by $c+d\in W$, then $x-c=y+d\in R$, and $R\cap W=S$. So $P',Q'$ are
at distance $d=h-k-l+2s$. Since $W\le L$, the intersections are exactly $C$ and $D$ if and only if
$L'\cap P'=L'\cap Q'=0$. Since $Sp(2m)$ acts transitively on pairs of Lagrangians at distance $d$~\cite{Tay}, we may
take $P'=Z^{\oplus m}$ and $Q'$ equal to $X$ on $d$ coordinates and $Z$ elsewhere; $L'$ is transverse to $P'$ with probability $c_m$, and is then the graph of a
uniform symmetric $m\times m$ matrix; transversality to $Q'$ is nonsingularity of a principal
$d\times d$ block, of probability $b_d$. The events for distinct $(C,D)$ are disjoint. The
one-Lagrangian statement is the case $Q=P$.
\end{proof}

\section{First moment}\label{sec:first}

Fix a menu of $q^n$ frames: all frames ($q=3$), or the $X/Z$ frames ($q=2$). In this section and Section~\ref{sec:two}, write $F$ for the maximum over the chosen menu.
Let $Y_k$ count the frames $P$ in the menu with $\dim(L\cap P)=k$, so that $\lambda_k=\E Y_k=q^n\mu_kc_{n-k}$.

\begin{lemma}\label{lem:first}
For every $k$, $\Prob(F\ge k)\le4\cdot2^{\Delta_k}$. For $k=r_q+O(1)$,
$\lambda_k=(D+o(1))\,2^{\Delta_k}$.
\end{lemma}
\begin{proof}
If $F\ge k$ some frame contains a $k$-subspace of $L$; the expected number of pairs $(P,C)$
with $C\le L\cap P$ and $\dim C=k$ is $q^n\mu_k\le4q^n2^{-k(k+1)/2}=4\cdot2^{\Delta_k}$. For the
asymptotics, the product formulas give
$\mu_k=2^{-k(k+1)/2}A_\infty^{-1}(1+O(2^{-k}+2^{k-n}))$ and $c_{n-k}\to c_\infty$. Euler's
identity $\prod_i(1+x^i)=\prod_i(1-x^{2i-1})^{-1}$ at $x=\tfrac12$ gives
$c_\infty=\prod_{i\ \mathrm{odd}}(1-2^{-i})$, hence $c_\infty/A_\infty=D$.
\end{proof}

\section{Two-point concentration}\label{sec:two}

Put $f_h(s)=s(2k-h)-(3s^2-s)/2$. We first bound each term of~\eqref{eq:exactpair} with $l=k$
crudely.

\begin{lemma}\label{lem:relaxed}
Let $n\ge2k+1$, $0\le s\le k$, and let $t_h(s)$ be the term~\eqref{eq:exactpair} with $l=k$. Then
$t_h(s)\le192\,\mu_k^2\,2^{f_h(s)}$, and $t_h(0)\le\gb nk\gb{n-k}k p_{2k}\le\mu_k^2$.
\end{lemma}
\begin{proof}
Drop $c\,b\le1$. A valid $D/S$ is a $(k-s)$-subspace of $(Q\cap C^\perp)/S$, which has dimension
$n-k$, so $\gb{h-k+s}{k-s}2^{(r_0-s)(k-s)}\le\gb{n-k}{k-s}$. By~\eqref{eq:gauss}, the number of
$C$ divided by $\gb nk$ is at most $16\cdot2^{-s(h-k+s)}$. Next,
$\gb{n-k}{k-s}/\gb{n-k}k\le4\cdot2^{-s(n-3k+s)}$ and
$p_{2k-s}/p_{2k}=\prod_{i=n-2k+1}^{n-2k+s}(2^i+1)\le3\cdot2^{s(n-2k)+s(s+1)/2}$, so
$\gb{n-k}{k-s}p_{2k-s}\le12\cdot2^{sk-s(s-1)/2}\gb{n-k}kp_{2k}$. Finally
\[
  \frac{\gb{n-k}kp_{2k}}{\gb nkp_k^2}=\prod_{i=0}^{k-1}
  \frac{(2^{n-k-i}-1)(2^{n-i}+1)}{(2^{n-i}-1)(2^{n-k-i}+1)}\le1,
\]
each factor being at most $1$. Multiplying, the exponent is
$-s(h-k+s)+sk-s(s-1)/2=f_h(s)$.
\end{proof}

\begin{remark}\label{rem:naive}
The constraint $\dim(L\cap P)=k$ is essential. The expected number of pairs of $k$-subspaces of
$L\cap P$ and $L\cap Q$ has a term of order $\mu^22^{k^2}$ already for $P=Q$, which contributes
$q^{-n}2^{k^2}=2^{(1+o(1))n\log_2q}$ to the normalized second moment at $k\approx r_q$. Counting
exact intersections removes these terms.
\end{remark}

\begin{proposition}\label{prop:fm}
For $k=r_q+O(1)$,
\[
  \frac{\E[Y_k(Y_k-1)]}{\lambda_k^2}\le1+O\bigl(2^{-k/4}(1+\lambda_k^{-1})\bigr).
\]
\end{proposition}

\begin{proof}
$\E[Y_k(Y_k-1)]=\sum_{h\ge1}N_hJ_h$, where $N_h=q^n\binom nh(q-1)^h$ is the number of ordered
pairs of frames at distance $h$ and $J_h=\sum_st_h(s)$. We divide by
$\lambda_k^2=q^{2n}\mu^2c_{n-k}^2\ge q^{2n}\mu^2/9$ and split into three ranges.

\emph{Close pairs, $1\le h\le k/2$.} By Lemma~\ref{lem:exactpair}, $t_h(s)=0$ unless
$s\ge k-h/2$. On $[k-h/2,\infty)$, $f_h$ is decreasing, because its vertex $(2k-h+\frac12)/3$ is at most
$k-h/2$ when $h\le2k-1$, and
$f_h(s+1)-f_h(s)=2k-h-3s-1\le-k+h/2-1\le-1$, so $J_h\le384\,\mu^22^{f_h(k-h/2)}$. Since
$f_h(k-h/2)=\frac12(k-\frac h2)(k-\frac h2+1)$, with $e=k(k+1)/2$ we get
\[
  f_h(k-\tfrac h2)=e-\bigl(\tfrac{kh}2-\tfrac{h^2}8+\tfrac h4\bigr)\le e-\tfrac{7kh}{16}.
\]
As $q^{-n}2^e=2^{-\Delta_k}=O(\lambda_k^{-1})$ and $n=O(k^2)$,
\[
  \sum_{1\le h\le k/2}\frac{N_hJ_h}{\lambda_k^2}
  =O\Bigl(\lambda_k^{-1}\sum_{h\ge1}\bigl((q-1)n\,2^{-7k/16}\bigr)^h\Bigr)=O(2^{-k/4}\lambda_k^{-1}).
\]

\emph{Intermediate pairs, $k/2<h<3k$.} Over real $s$, $f_h(s)\le(2k-h+\tfrac12)^2/6$, and this is at most $(3k+1)^2/24$ because
$|2k-h+\frac12|\le\frac{3k+1}2$ for $k/2<h<3k$.
There are at most $3k(qn)^{3k}$ frames at such distances from a given one, so this range
contributes at most $q^{-n}2^{(3k+1)^2/24+O(k\log n)}=2^{-\frac14n\log_2q+O(\sqrt n\log n)}$,
because $\tfrac38k^2=\tfrac34n\log_2q+O(\sqrt n)$.

\emph{Distant pairs, $h\ge3k$.} For $s\ge1$, $f_h(s)\le-ks-(3s^2-s)/2$, so these terms
contribute $O(2^{-k})$ in total. For $s=0$,
\[
  \frac{t_h(0)}{\mu^2c_{n-k}^2}=
  \frac{\gb hk2^{r_0k}}{\gb nk}\cdot\frac{\gb{h-k}k2^{r_0k}}{\gb{n-k}k}\cdot
  \frac{\gb{n-k}kp_{2k}}{\gb nkp_k^2}\cdot\frac{c_{n-2k}b_{h-2k}}{c_{n-k}^2}.
\]
The first two factors are products of ratios $(1-2^{-(h-i)})/(1-2^{-(n-i)})$ (respectively with
$h-k$ and $n-k$), hence at most $1$; the third is at most $1$ by Lemma~\ref{lem:relaxed}; and the
last is $1+O(2^{-k})$ because $b_d\to\prod_{i\ \mathrm{odd}}(1-2^{-i})=c_\infty$. Since
$\sum_hN_h\le q^{2n}$, the distant pairs contribute at most $1+O(2^{-k})$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:two} and~\ref{thm:lagr} (two-point part)]
Take $q=3$. Since $F<k$ forces $Y_k=0$, Chebyshev's inequality and Proposition~\ref{prop:fm}
give
\[
  \Prob(F<k)\le\frac{\Var Y_k}{\lambda_k^2}
  =\frac1{\lambda_k}+\frac{\E[Y_k(Y_k-1)]}{\lambda_k^2}-1
  \le\frac1{\lambda_k}+O\bigl(2^{-k/4}(1+\lambda_k^{-1})\bigr).
\]
As $|r-j|\le\frac12$ and $\Delta_k=(r-k)(r+k+1)/2$, we have $\Delta_{j-1}\ge(r+j)/4$ and
$\Delta_{j+1}\le-(r+j+2)/4$. With Lemma~\ref{lem:first} this gives
$\Prob(F<j-1)+\Prob(F\ge j+1)=O(2^{-\eta\sqrt n})$. By~\eqref{eq:graphpatch} the same holds
for $a(G_n)$, with an extra factor $3$; only the failure event is conditioned, the moment
estimates are unconditional.

For the variance, let $F'$ be $F$ clipped to $[j-1,j]$. Then $\Var F'\le\frac14$ and
$\E(F-F')^2\le n^2\Prob(F\notin\{j-1,j\})=o(1)$, also under $\mathcal E$, and the triangle
inequality in $L^2$ gives $\Var F\le\frac14+o(1)$.

For the density-one statement, suppose $\Delta_{\lfloor r\rfloor}\ge\log_2n$ and
$\Delta_{\lceil r\rceil}\le-\log_2n$. Then $\lambda_{\lfloor r\rfloor}\ge n$, so
$\Prob(F<\lfloor r\rfloor)=O(1/n)$, and $\Prob(F\ge\lceil r\rceil)\le4/n$. Since $\Delta_t$
increases with slope $\log_23$ in $n$, these inequalities fail only for $n$ within $O(\log N)$
of one of the $O(\sqrt N)$ values $t(t+1)/(2\log_23)\le N+O(\log N)$.
\end{proof}

\begin{remark}
If $\Delta_j\to\delta$ along a subsequence, then $\lambda_j\to D2^\delta$ and
$\E[Y_j(Y_j-1)]/\lambda_j^2\to1$: for the lower bound use only the $s=0$ terms at
$h\ge3j$, whose four product factors in the proof of Proposition~\ref{prop:fm} are
$1+O(2^{-j})$ uniformly there (since $h-2j\ge j$ and $n-2j\ge j$ for large $n$).
These distances account for $1-o(1)$ of all ordered frame pairs. The upper bound follows
from Proposition~\ref{prop:fm}. This gives only
$\lambda_j/(1+\lambda_j)-o(1)\le\Prob(Y_j>0)\le\lambda_j$. We do not claim a limit law there.
\end{remark}

\section{A variance bound for every \texorpdfstring{$n$}{n}}\label{sec:conc}

\begin{lemma}\label{lem:lip}
If $\dim(L\cap M)=n-1$ then $|F(L)-F(M)|\le1$.
\end{lemma}
\begin{proof}
For each frame $P$, $(L\cap M)\cap P$ has codimension at most one in $M\cap P$, so
$\dim(L\cap P)\ge\dim(M\cap P)-1$. Maximize over $P$ and use symmetry.
\end{proof}

\begin{proof}[Proof of the bounds for every $n$ in Theorem~\ref{thm:lagr}]
Let $\mathcal D_n$ be the graph on Lagrangians with $L\sim M$ if $\dim(L\cap M)=n-1$, the dual
polar graph of $Sp(2n,2)$. It is regular of degree $2(2^n-1)$ with eigenvalues
$\theta_i=2^{n-i+1}-2^i-1$, $0\le i\le n$~\cite[\S3]{LT}, so the random walk on it has spectral
gap $\gamma=1-\theta_1/\theta_0=(2^n+1)/(2^{n+1}-2)$. By the Poincar\'e inequality and
Lemma~\ref{lem:lip},
\[
  \Var F(L)\le\frac1{2\gamma}\,\E_{L\sim M}\bigl(F(L)-F(M)\bigr)^2\le\frac{2^n-1}{2^n+1}.
\]
By~\eqref{eq:graphpatch}, $\Var a(G_n)\le\E[(F-\E F)^2\mid\mathcal E]\le3\Var F(L)<3$.
\end{proof}

\section{Principal coranks}\label{sec:corank}

The vertex-nullity interlace polynomial~\cite{ABS04,AH04} is
$q_N(G;x)=\sum_{S\subseteq V(G)}(x-1)^{\corank B[S]}$, where $B$ is the binary
adjacency matrix. Thus its degree is the largest principal corank: all
terms of highest degree have leading coefficient $1$. The global interlace
polynomial $Q$ has degree $a(G)$~\cite{AH04,DP05,RP05}.
Theorems~\ref{thm:corank}(b) and~\ref{thm:two} therefore also give two-point
concentration for these two degrees. These polynomial and spectral identities
are prior results, not new invariants.

\begin{proof}[Proof of Theorem~\ref{thm:corank}\textup{(a)}]
Use the menu of $2^n$ frames with only $X$ and $Z$. By~\eqref{eq:nullity},
$F_{XZ}(L_A)=\max_S\corank A[S]$, and conditional on $\mathcal E$ the matrix $A$ is uniform
symmetric. Lemmas~\ref{lem:exactpair}, \ref{lem:first} and~\ref{lem:relaxed} and
Proposition~\ref{prop:fm} hold for $q=2$, since they use only $\dim(P\cap Q)$ and the number
$\binom nh$ of $X/Z$ frames at distance $h$ from a given one. The proof of Theorem~\ref{thm:two}
then applies verbatim.
\end{proof}

For part (b) the right model is orthogonal rather than symplectic. Let
$\mathsf Q(x,z)=\sum_ix_iz_i$, a hyperbolic quadratic form on $\F^{2n}$ whose polarization is
$\omega$. A subspace is \emph{singular} if $\mathsf Q$ vanishes on it. For symmetric $B$, $L_B$
is singular if and only if $B$ has zero diagonal, i.e.\ is an adjacency matrix; the lines $X$
and $Z$ are singular and $Y$ is not, so the $X/Z$ frames are maximal singular subspaces. Let
$N_m=\prod_{i=0}^{m-1}(2^i+1)$ be the number of maximal singular subspaces in rank $m$,
$p'_w=N_{n-w}/N_n$, $c'_m=2^{m(m-1)/2}/N_m\ge\frac15$ the probability of transversality to
$\mathbf Z$ (given which $L=L_B$ with $B$ the adjacency matrix of $G(n,1/2)$), and $b'_d$ the
probability that a uniform alternating $d\times d$ matrix is nonsingular: $b'_d=0$ for odd $d$
and $b'_{2t}=\prod_{i=1}^t(1-2^{1-2i})$.

\begin{lemma}[Orthogonal pair law]\label{lem:orthpair}
For $L$ uniform among maximal singular subspaces and $X/Z$ frames $P,Q$ at distance $h$, the
joint law of $(\dim L\cap P,\dim L\cap Q,\dim L\cap P\cap Q)$ is given by~\eqref{eq:exactpair}
with $p,c,b$ replaced by $p',c',b'$, and $\Prob(\dim(L\cap P)=k)=\gb nkp'_kc'_{n-k}$.
\end{lemma}
\begin{proof}
We use four standard facts about the hyperbolic quadric of rank $n$ over $\F$~\cite{Tay}: there
are $N_n$ maximal singular subspaces; for a singular $W$, the form induced on $W^\perp/W$ is
hyperbolic of rank $n-\dim W$, and the maximal singular subspaces containing $W$ correspond to
those of $W^\perp/W$ (so the image $L'$ below is uniform); the orthogonal group $O^+(2m,2)$ acts
transitively on pairs of maximal singular subspaces with intersection of given dimension (Witt's
theorem); and the maximal singular subspaces transverse to $\mathbf Z$ are exactly the $L_B$ with
$B$ alternating. The rest is as for Lemma~\ref{lem:exactpair}. Every subspace of an $X/Z$ frame is singular, and singular
$C,D$ with $C\perp D$ span a singular $W$. The quotient $W^\perp/W$ carries the induced hyperbolic
form of rank $m$, in which $L'$ is a uniform maximal singular subspace and $P',Q'$ are maximal
singular at distance $d$; in adapted coordinates $L'$ transverse to $P'$ is the graph of a uniform
alternating matrix, and transversality to $Q'$ is nonsingularity of a principal $d\times d$
block.
\end{proof}

\begin{lemma}\label{lem:orthrelaxed}
In the setting of Lemma~\ref{lem:orthpair}, let $n\ge2k+1$, $0\le s\le k$, and let $t'_h(s)$ be the
term of the orthogonal pair law with $l=k$, and $\mu'=\gb nkp'_k$. Then
$t'_h(s)\le192\,\mu'^2\,2^{f_h(s)-s}$ and $t'_h(0)\le\gb nk\gb{n-k}kp'_{2k}\le\mu'^2$.
\end{lemma}
\begin{proof}
Follow the proof of Lemma~\ref{lem:relaxed}; the counts of $C$ and $D$ are the same, so only the
two ratios involving $p'$ change. First,
\[
  \frac{p'_{2k-s}}{p'_{2k}}=\prod_{i=n-2k}^{n-2k+s-1}(2^i+1)
  \le3\cdot2^{s(n-2k)+s(s-1)/2},
\]
using $\prod_{i\ge1}(1+2^{-i})<3$ and $n-2k\ge1$. This is the symplectic bound with
$s(s+1)/2$ replaced by $s(s-1)/2$, which lowers the exponent by $s$. Second,
\[
  \frac{\gb{n-k}kp'_{2k}}{\gb nkp'^2_k}
  =\prod_{i=0}^{k-1}\frac{(2^{n-k-i}-1)(2^{n-1-i}+1)}{(2^{n-i}-1)(2^{n-k-1-i}+1)}
  =\prod_{i=0}^{k-1}\frac{(a_i-1)(b_i+2)}{(b_i-1)(a_i+2)},
\]
with $a_i=2^{n-k-i}<b_i=2^{n-i}$. Each factor is at most $1$, since
$(a-1)(b+2)\le(b-1)(a+2)$ is equivalent to $3a\le3b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:corank}\textup{(b)}]
Let $Y'_k$ count $X/Z$ frames with $\dim(L\cap P)=k$. As in Lemma~\ref{lem:first},
$\mu'_k=2^{-k(k-1)/2}A_\infty^{-1}(1+o(1))$ and $c'_m\to c_\infty/2$, so
$\lambda'_k=2^n\mu'_kc'_{n-k}=(D+o(1))2^{\Delta'_k}$ with
$\Delta'_k=n-1-k(k-1)/2=(r'-k)(r'+k-1)/2$, and $\Prob(F_{XZ}(L)\ge k)\le8\cdot2^{\Delta'_k}$.

We follow the proof of Proposition~\ref{prop:fm} with $q=2$, Lemma~\ref{lem:orthrelaxed} in
place of Lemma~\ref{lem:relaxed}, and $e'=k(k-1)/2$ in place of $e$, so that
$2^{-n}2^{e'}=O(1/\lambda'_k)$. \emph{Close pairs.} Still $t'_h(s)=0$ unless $s\ge k-h/2$, and
$f_h(s)-s$ is decreasing there with steps at most $-2$. At $s=k-h/2$,
$f_h(s)-s=\frac12(k-\frac h2)(k-\frac h2-1)\le e'-\frac{7kh}{16}+\frac h2$, and the close range
contributes $O(2^{-k/4}/\lambda'_k)$ as before. \emph{Intermediate pairs.} The bound
$f_h(s)-s\le f_h(s)$ gives the same estimate. \emph{Distant pairs, $s\ge1$.} Again $O(2^{-k})$.
\emph{Distant pairs, $s=0$.} The first three factors in the proof of Proposition~\ref{prop:fm}
are at most $1$ (the third by Lemma~\ref{lem:orthrelaxed}). For the last factor, $b'_d=0$ for odd
$d$, so it vanishes for odd $h$. For even $h$ we use that $c'_m=\frac12\prod_{i=1}^{m-1}(1+2^{-i})^{-1}$
decreases to $c_\infty/2$ and $b'_{2t}=\prod_{i=1}^t(1-2^{1-2i})$ decreases to
$\prod_{i\ \mathrm{odd}}(1-2^{-i})=c_\infty$, with $b'_{2t}\le c_\infty(1+O(2^{-2t}))$ and
$c'_{n-2k}\le c'_{n-k}(1+O(2^{-(n-2k)}))$. Since $h-2k\ge k$ and $n-2k\ge k$ for large $n$,
\[
  \frac{c'_{n-2k}\,b'_{h-2k}}{c'^2_{n-k}}\le\frac{c_\infty(1+O(2^{-k}))}{c_\infty/2}=2\bigl(1+O(2^{-k})\bigr).
\]
Because $\sum_{h\ \mathrm{even}}\binom nh=2^{n-1}$, and pairs at distance $h<3k$ are a
$2^{-n+O(k\log n)}$ fraction of all pairs, the distant pairs contribute at most $1+O(2^{-k})$.
The proof of Theorem~\ref{thm:two} now applies with $r'$ in place of $r$, and with
$\Prob(\mathcal A\mid\mathcal E')\le5\Prob(\mathcal A)$ by $c'_m\ge\frac15$.
\end{proof}

The parity is visible directly: $\corank B[S]\equiv|S|\pmod2$ for alternating $B$.
One may also center the two-point window at the root of $r'(r'-1)/2=n$, namely $r_2+1$:
this shifts the exponent $\Delta'_k$ by only one, so the same first- and second-moment
tail bounds still apply. The roots differ by $O(1/\sqrt n)$; when their nearest integers
differ, both two-point statements hold simultaneously with high probability.
No conditioning on a single spinor family is needed for this observation.

\begin{remark}\label{rem:coupling}
If $B$ is the adjacency matrix of $G(n,1/2)$ and $u$ an independent uniform vector, then
$A=B+uu^{\mathsf T}$ is uniform symmetric, and $L_A$, $L_B$ agree on $\{u^{\mathsf T}x=0\}$, so
the two maximal principal coranks differ by at most one, by the argument of
Lemma~\ref{lem:lip} applied to $F_{XZ}$. With part (a) this only places $\max_S\corank B[S]$ among four
consecutive values.
\end{remark}

\section{Quantum consequences}\label{sec:quantum}

This section uses only the identification of stabilizer states with Lagrangians; we state no
result about other states.

\begin{corollary}\label{cor:pauli}
For a stabilizer state with unsigned stabilizer group $L$, the largest probability of a complete
outcome of a measurement in a product of single-qubit Pauli bases is $2^{-n+F(L)}$; for the
graph state $|G\rangle$ it is $2^{-n+a(G)}$. Consequently, for a uniformly random stabilizer
state or graph state this probability is $2^{-n+j-1}$ or $2^{-n+j}$ with probability
$1-O(2^{-\eta\sqrt n})$, with $j$ as in Theorem~\ref{thm:two}.
\end{corollary}
\begin{proof}
Choose the commuting representatives of $P$ by multiplying the selected single-qubit Pauli
operators, with the identity representing zero. This gives a group isomorphic to $P$.
The stabilizer signs restrict to a character on $L\cap P$ with respect to these representatives.
A product-basis outcome is a character $\chi$ of $P$; its projector is the sum of the
representatives weighted by $\chi$, divided by $2^n$. Its expectation in the state is therefore
$2^{-n}$ times the sum of the products of $\chi$ and the stabilizer character over $L\cap P$.
By character orthogonality this is $2^{-n+\dim(L\cap P)}$ for each extending character and zero
otherwise, so there are exactly $2^{n-\dim(L\cap P)}$ equiprobable outcomes. Maximize over $P$ and use
Proposition~\ref{prop:identity} and Theorems~\ref{thm:two} and~\ref{thm:lagr}.
\end{proof}

\begin{corollary}\label{cor:ge}
Let $E_g(\psi)=-\log_2\max_\phi|\langle\phi|\psi\rangle|^2$, the maximum over product states.
For every graph $G$, $E_g(|G\rangle)\le n-a(G)$. Hence for a uniformly random graph state or
stabilizer state, $E_g\le n-j+1=n-c\sqrt n+O(1)$ with probability $1-O(2^{-\eta\sqrt n})$.
\end{corollary}
\begin{proof}
The outcome states of a product Pauli measurement are product states, so
\[\max_\phi|\langle\phi|\psi\rangle|^2\ge2^{-n+F(L)}.\qedhere\]
\end{proof}

Corollary~\ref{cor:ge} is an upper bound only. Together with the lower bound
$E_g\ge n-\kappa_2\sqrt n\log n$ of~\cite{GHH} it pins $E_g$ to $n-\tilde\Theta(\sqrt n)$; it does
not identify the constant. Ghosh, Hangleiter and Helsen~\cite[Lemma~14]{GHH}
already identify the optimum over real stabilizer product states with the
principal-corank statistic of the graph adjacency matrix. They analyze overlapping
principal blocks through conditional ranks and a rank-process estimate
~\cite[Sec.~V.B, Lemmas~17--18]{GHH}. Their Theorem~9 derives an expectation
bound on geometric entanglement for square $n$; our Theorem~\ref{thm:corank}(b)
gives the sharp leading constant and two-point concentration for the corank statistic.
The lemma and theorem numbers refer to the published version of~\cite{GHH}. Grier, Pashayan and
Schaeffer~\cite{GPS} study the computational complexity and applications of nearest stabilizer
product state problems; our result concerns the random-instance extremal value, not an
efficient algorithm.

\section{Prime fields}\label{sec:qudit}

In this section $\ell$ is a fixed prime (we keep $p_w$ for containment probabilities). Let
$V=\mathbb F_\ell^{2n}$ with $\omega((x,z),(x',z'))=x\cdot z'-z\cdot x'$, and let a frame choose one
of the $\ell+1$ lines of $\mathbb F_\ell^2$ at each coordinate. For a pure $n$-qudit stabilizer
state with Lagrangian $L$, each possible outcome in a fixed product Pauli measurement frame $P$ has probability
$\ell^{-n+\dim(L\cap P)}$; the optimum over frames is obtained by maximizing $\dim(L\cap P)$,
as in Section~\ref{sec:quantum}.

\begin{theorem}\label{thm:qudit}
Let $L$ be a uniform Lagrangian of $\mathbb F_\ell^{2n}$ and $F_\ell(L)=\max_P\dim(L\cap P)$ over the
$(\ell+1)^n$ frames. Let $r$ be the positive root of $r(r+1)/2=n\log_\ell(\ell+1)$ and $j$ an
integer nearest to $r$. Then $F_\ell(L)\in\{j-1,j\}$ with probability $1-O(\ell^{-\eta\sqrt n})$
and $\Var F_\ell(L)\le\frac14+o(1)$; outside a set of sizes of density zero,
$F_\ell(L)=\lfloor r\rfloor$ with probability $1-O(1/n)$. The same holds for $L_A$ with $A$ a
uniform symmetric matrix over $\mathbb F_\ell$.
\end{theorem}
\begin{proof}
We go through Sections~\ref{sec:exact}--\ref{sec:two}, replacing $2$ by $\ell$.

\emph{Counts.} Gaussian binomials are taken in base $\ell$, and
$\ell^{j(m-j)}\le\gb mj_\ell\le4\,\ell^{j(m-j)}$, since $\prod_{i\ge1}(1-\ell^{-i})^{-1}\le4$. There
are $T_m=\prod_{i=1}^m(\ell^i+1)$ Lagrangians in $\mathbb F_\ell^{2m}$, so $p_w=T_{n-w}/T_n$; a
uniform Lagrangian meets a fixed one trivially with probability $c_m=\ell^{m(m+1)/2}/T_m\ge\frac13$
(the graphs of the $\ell^{m(m+1)/2}$ symmetric matrices); and a uniform symmetric $d\times d$
matrix over $\mathbb F_\ell$ is nonsingular with probability
$b_d=\prod_{i=1}^{\lceil d/2\rceil}(1-\ell^{1-2i})$~\cite{MW,LLMPSZ} (for $\ell=2$ this is~\eqref{eq:bh}).

\emph{Pair law.} The proof of Lemma~\ref{lem:exactpair} uses only linear algebra over the field,
the transitivity of $Sp(2m,\ell)$ on pairs of Lagrangians with intersection of given dimension
(Witt's theorem~\cite{Tay}), and the description of Lagrangians transverse to a fixed one as graphs
of symmetric matrices. So~\eqref{eq:exactpair} holds with $2$ replaced by $\ell$.

\emph{First moment.} There are $\binom nh\ell^h$ frames at distance $h$ from a given one, and
$q=\ell+1$. As in Lemma~\ref{lem:first}, $\mu_k=\ell^{-k(k+1)/2}A_{\ell,\infty}^{-1}(1+o(1))$ with
$A_{\ell,\infty}=\prod_{i\ge1}(1-\ell^{-i})$, and Euler's identity at $x=1/\ell$ gives
$c_\infty=\prod_{i\ \mathrm{odd}}(1-\ell^{-i})$, so $\lambda_k=(D_\ell+o(1))\ell^{\Delta_k}$ with
$\Delta_k=n\log_\ell(\ell+1)-k(k+1)/2$ and $D_\ell=\prod_{i\ge1}(1-\ell^{-2i})^{-1}$.

\emph{Relaxed bound.} The proof of Lemma~\ref{lem:relaxed} goes through word for word with the
base-$\ell$ estimates above, since it used only~\eqref{eq:gauss} and
$\prod_{i\ge1}(1+2^{-i})<3$, and both hold with $\ell$ in place of $2$. It gives
$t_h(s)\le192\,\mu_k^2\,\ell^{f_h(s)}$; the third ratio is again a product of factors
$(\ell^{n-k-i}-1)(\ell^{n-i}+1)/((\ell^{n-i}-1)(\ell^{n-k-i}+1))\le1$.

\emph{Second moment.} The three ranges of Proposition~\ref{prop:fm} are unchanged, with
$\log_2$ replaced by $\log_\ell$ and $N_h=(\ell+1)^n\binom nh\ell^h$. In the distant range the last
factor tends to $b_\infty/c_\infty=1$, since
$b_\infty=\prod_{i\ge1}(1-\ell^{1-2i})=\prod_{i\ \mathrm{odd}}(1-\ell^{-i})=c_\infty$.

\emph{Conclusion.} Chebyshev's inequality, the variance clipping and the density-one argument
are those of Theorem~\ref{thm:two}, and for $L_A$ the transversality patch has probability
$c_n\ge\frac13$.
\end{proof}

\section{Open problems}\label{sec:open}

{\sloppy
(1) \emph{The resonant law.} Along subsequences where $\Delta_j\to\delta$, is $Y_j$
asymptotically Poisson with mean $\lambda=D2^\delta$ for uniform $L$? If so, the negligible
upper tail above $j$ gives $\Prob(F(L)<j)\to e^{-\lambda}$.
A graph-state limit additionally requires control of the law conditioned on
$\mathcal E$; the constant-probability patch alone transfers vanishing failure probabilities,
not nontrivial limiting probabilities. A factorial-moment approach would require joint
intersection laws for three or more frames. (2) Is there a polynomial-time algorithm that finds an edgeless
vertex-minor with $(c-\varepsilon)\sqrt n$ vertices in $G(n,1/2)$? (3) The vertex-minor Ramsey
conjecture $R_{vm}(k)\le\mathrm{poly}(k)$ of~\cite{AFFMP} is about atypical graphs, on which our
results say nothing. (4) Determine the true order and, if an asymptotic equivalent exists, the leading constant of
$n-E_g$ for random stabilizer states. An upper bound on this deficit requires
a lower bound on $E_g$ over all product states.\par}

\paragraph{Provenance.} John Tripodo directed the research. OpenAI and Anthropic models contributed to the mathematics, manuscript, check programs and Lean formalization. The main theorems rest on the written proofs. No independent human proof verification is claimed.

\appendix

\section{Exact finite checks}\label{app:checks}

None of the following verifies an asymptotic inequality; those rest on the written proofs. The
programs and their recorded outputs are in the companion repository \companion{}, with paths
relative to its root; each command was rerun
on 1 December 2026 and reproduced its recorded output, which is stored next to the program.
The slowest, the exact moment evaluation, takes about three minutes.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash\footnotesize}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}@{}}
\toprule
Command & What it checks (recorded result)\\
\midrule
\texttt{node two\_point/check.js} &
Lemma~\ref{lem:exactpair} against a literal enumeration of all pairs of isotropic spans, every
Lagrangian, every frame distance, $n\le4$ (23{,}552 pairs, 447 strata; all pass)\\
\texttt{python3 two\_point/independent\_pair\_law.py 1 2 3 4 5} &
Lemma~\ref{lem:exactpair} and the one-kernel law by an independent program, exact rationals,
every $h,k,l$, $n\le5$ (75{,}735 Lagrangians at $n=5$; all pass)\\
\texttt{python3 alternating/orthogonal\_pair\_law.py 1 2 3 4 5 6} &
Lemma~\ref{lem:orthpair}, exact, $n\le6$ (151{,}470 maximal singular subspaces at $n=6$; all pass)\\
\texttt{python3 alternating/moment\_ratio.py 30 60 120 240} &
exact evaluation of~\eqref{eq:exactpair}: $\lambda_k/(D2^{\Delta_k})$ and, at $k=j-1$,
$\E[Y_k(Y_k-1)]/\lambda_k^2$ equal $1.0000$ at $n=240$ in all three models\\
\texttt{python3 checks/check.py 2 3 4} &
$T_n$, the dual polar spectrum, $\Var F\le(2^n-1)/(2^n+1)$, $\Var(F\mid\mathcal E)\le3$ and
Lemma~\ref{lem:lip} on every edge, all Lagrangians, $n\le4$\\
\texttt{python3 checks/identity.py 3 4 5 6} &
Proposition~\ref{prop:identity} for every labeled graph on at most $6$ vertices\\
\texttt{python3 qudit/qudit\_pair\_law.py 3 1 2 3 4} (and \texttt{5 1 2 3}, \texttt{7 1 2}) &
the $\mathbb F_p$ pair law for $p=3$, $n\le4$ (91{,}840 Lagrangians); $p=5$, $n\le3$; $p=7$, $n\le2$\\
\texttt{python3 qudit/qudit\_moment\_ratio.py 3 30 60 120} (and \texttt{5 30 60 120}) &
exact moment ratios for $p=3,5$ and $n\le120$ (both $1.0000$ to four places at $n=120$, $k=j-1$)\\
\bottomrule
\end{tabular}
\end{center}

\section{Formalized steps}\label{app:lean}

The arithmetic, linear-algebra, counting and finite-probability steps are formalized in
Lean~4 (toolchain \texttt{v4.31.0-rc1}). The companion repository holds two Lake projects:
\begin{itemize}
\item \texttt{vertex-minor-threshold-lean}, which needs no Mathlib;
\item \texttt{vertex-minor-threshold-mathlib}, which uses Mathlib at commit \texttt{0ed37c9}.
\end{itemize}
\noindent To rebuild from a clean checkout and audit axioms:
\begin{verbatim}
cd vertex-minor-threshold-lean
lake build                        # 10 jobs from a clean checkout
lake env lean AxiomAudit.lean
cd ../vertex-minor-threshold-mathlib
lake build                        # pinned Mathlib, then 6 modules
lake env lean AxiomAudit.lean
\end{verbatim}
On 1 December 2026 both public projects built cleanly. The axiom audits cover 50 declarations in the first and 24 in the second. Every audited theorem depends on at most
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; there is no
\texttt{sorry} and no added axiom.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.75\textwidth}@{}}
\toprule
Lean module & Statements used in this paper\\
\midrule
\multicolumn{2}{@{}l}{\emph{Without Mathlib}}\\
\texttt{Gaussian} & the bounds~\eqref{eq:gauss}\\
\texttt{GaussProduct} & $\gb mj\prod_{i<j}(2^{j-i}-1)$ equals the falling product
$\prod_{i<j}(2^{m-i}-1)$; Pascal's rule; $\gb aj2^{bj}\le\gb{a+b}j$\\
\texttt{Constants} & $\prod_{i\le n}(2^i+1)\le3\cdot2^{n(n+1)/2}$, i.e.~\eqref{eq:patch}; the closed form
of MacWilliams' recurrence and $b_d\ge\frac5{12}$~\eqref{eq:bh}\\
\texttt{Patch} & the sharper $2\prod_{i\le n}(2^i+1)\le5\cdot2^{n(n+1)/2}$ and the orthogonal
constant $c'_m\ge\frac15$\\
\texttt{Relaxed} & Lemmas~\ref{lem:relaxed} and~\ref{lem:orthrelaxed} as stated, with the
constants $192$ and $192\cdot2^{f-s}$; the third-factor bound
$\gb{n-k}kp_{2k}\le\gb nkp_k^2$ in the proof of Proposition~\ref{prop:fm}; the first-moment
estimate $\gb nk\,p_k2^{k(k+1)/2}\le4$ behind Lemma~\ref{lem:first}\\
\texttt{Exponents} & the exponent identities of Lemma~\ref{lem:relaxed}; the spectral-gap arithmetic
$\gamma>\frac12$ of Section~\ref{sec:conc}\\
\texttt{TwoPoint} & the steps of Proposition~\ref{prop:fm}: $2s\ge2k-h$ on the close range, the step
loss, the bound at the real left end, the $7kh/16$ loss, $(3k+1)^2/24$ on the intermediate range,
$\Delta_k=(r-k)(r+k+1)/2$; the orthogonal versions used in Theorem~\ref{thm:corank}(b)\\
\midrule
\multicolumn{2}{@{}l}{\emph{With Mathlib}}\\
\texttt{PairConstraint} & the support constraint $h\ge k+l-2s$ of Lemmas~\ref{lem:exactpair}
and~\ref{lem:orthpair}, for any nondegenerate form and isotropic $L,P,Q$\\
\texttt{FramePairs} & $N_h=q^n\binom nh(q-1)^h$ and $\sum_hN_h=q^{2n}$\\
\texttt{Nullity} & equation~\eqref{eq:nullity}, over any field, as
$\dim(L_A\cap P)=\dim\ker(A[S]-\operatorname{diag}d)$\\
\texttt{Lip} & Lemma~\ref{lem:lip} and Remark~\ref{rem:coupling}, for any finite family of frames\\
\texttt{SecondMoment} & the Chebyshev step $\Prob(F<k)\,\lambda_k^2\le\Var Y_k$, the identity
$\Var Y/\lambda^2=1/\lambda+\E[Y(Y-1)]/\lambda^2-1$, the variance clipping
($\Var F'\le\frac14$, $\E(F-F')^2\le n^2\Prob(F\ne F')$, the $L^2$ triangle inequality),
and the conditioning steps behind~\eqref{eq:graphpatch}, all over a finite uniform space\\
\texttt{Euler} & Euler's identity in the finite form
$\prod_{i\le N}(1+x^i)\prod_{i\le N}(1-x^{2i-1})=\prod_{N<i\le2N}(1-x^i)$\\
\bottomrule
\end{tabular}
\end{center}

\noindent Not formalized: the subspace counts and the completion step of
Lemmas~\ref{lem:exactpair} and~\ref{lem:orthpair}, Proposition~\ref{prop:identity}, the dual
polar spectrum and the Poincar\'e inequality, the derivation of MacWilliams' recurrence, the
quantum corollaries, and every asymptotic estimate (including the limit in Euler's identity).
The Lean development does not certify any of the main theorems.

\end{document}